\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,array,tabularx,longtable,enumitem,float}
\usepackage[expansion=false]{microtype}
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage{graphicx}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,urlcolor=urlgreen,bookmarksnumbered=true,pdflang={en}]{hyperref}
\newtheorem{thm}{Theorem}

\newtheorem{cor}[thm]{Corollary}

\newcommand{\mathscr}[1]{\mathfrak{#1}}

\newcommand{\markbox}[1]{\par\smallskip\noindent#1\par\smallskip}
\hypersetup{pdftitle={Isofrequency pairs of orbits in Schwarzschild spacetime},pdfauthor={Santiago Pineda Montoya and Vedran Menđušić}}
\title[Isofrequency Schwarzschild orbits]{Isofrequency pairs of orbits in Schwarzschild spacetime}
\author[S. Pineda Montoya]{Santiago Pineda Montoya}
\address{Santiago Pineda Montoya, Independent Researcher, Colombia}
\email{sapinedamoscience@gmail.com}
\urladdr{\href{https://orcid.org/0000-0001-5736-6634}{ORCID 0000-0001-5736-6634}}
\author[V. Men{\dj}u\v{s}i\'c]{Vedran Men{\dj}u\v{s}i\'c}
\address{Vedran Men{\dj}u\v{s}i\'c, Independent Researcher, Croatia}
\date{}
\makeatletter
\def\@@and{and}

\let\OriginalAuthors\@setauthors
\def\@setauthors{\OriginalAuthors\par\nobreak\smallskip
  \centerline{\normalfont\small\itshape Research Manuscript}}
\makeatother
\begin{document}
\begin{abstract}
For bound timelike geodesics we parametrise each curve of fixed frequency ratio by means of the square of a complete elliptic integral. We prove a global bound with optimal constants for recovering the eccentricity from this ratio and the contrast between the angular velocities at the two apsides. For two orbits with the same frequencies, the difference in mean clock rates is the signed area in the energy-period plane divided by the common radial period. Near the circular threshold we compute the leading term of this difference and derive its cubic scaling law. As the eccentricity approaches one, we prove uniqueness of the long-period branch. Seven pairs illustrate the results, with independent checks by numerical quadrature.
\end{abstract}
\maketitle
\section{How much information the frequencies contain}
In units with $G=c=M=1$, where $M$ is the central mass, let $T$ be the radial period in Schwarzschild time, $\mathcal T$ the proper-time period and $\Phi$ the angle swept out between successive pericentres. Define
\[
 \Omega_r=\frac{2\pi}{T},\qquad \Omega_\varphi=\frac{\Phi}{T},\qquad
 \nu=\frac{\Omega_\varphi}{\Omega_r},\qquad Z=\frac{\mathcal T}{T}.
\]
We study bound timelike geodesics in the equatorial plane with positive angular momentum. The periods here cover one complete radial cycle. The null scattering arc of \cite{PG01} poses a different endpoint problem. Restoring $M$ gives the dimensionless combinations $T/M$, $\mathcal T/M$ and $M\Omega_i$ in the numerical formulae. We keep the central mass fixed when comparing two orbits.

In the test-particle regime the frequencies of the harmonics of the radiation source take the form \cite[Eq. (2)]{kkt}
\[
 \omega_{nj}=n\Omega_r+j\Omega_\varphi,\qquad n,j\in\mathbb Z .
\]
Warburton, Barack and Sago \cite{wbs} showed that physically distinct orbits can share both frequencies. They then share this entire list of frequencies, even when the mode labels are retained. The harmonic coefficients require a further calculation.

\markbox{\textbf{Example.} For $\nu=5$ we find two orbits with $\Omega_r\simeq0.0128565863882$ and eccentricities $0.09994035$ and $0.31646816$. Between these orbits, $Z$ changes by $1.98\cdot10^{-5}$ and the orbital contrast defined in \S{}3 changes by $0.17673$.}

We ask what additional information distinguishes the orbits and how the precision of this distinction deteriorates near the threshold. The answer concerns the underlying geodesic dynamics. Radiation reaction, secular evolution, spin and fitting to detector data lie outside the model.

\section{\texorpdfstring{All orbits with fixed frequency ratio $\nu$}{All orbits with fixed frequency ratio ν}}
The eccentricity $e$ and the dimensionless semilatus rectum $\ell$ satisfy $0\le e<1$ and $\ell>6+2e$. In the circular limit the radial frequency is understood to be that of an infinitesimal oscillation. The Darwin parameter $\chi$ gives the radius $r=\ell/(1+e\cos\chi)$. Let
\[
 v=\ell-6-2e\cos\chi,\qquad
 E=\sqrt{\frac{(\ell-2)^2-4e^2}{\ell(\ell-3-e^2)}},\qquad
 L=\frac{\ell}{\sqrt{\ell-3-e^2}}.
\]
Here $E,L$ denote energy and angular momentum per unit particle mass. The orbital equations \cite[Eqs. (5)--(10)]{wei} give
\begin{align}
 \frac{d\varphi}{d\chi}&=\sqrt{\frac{\ell}{v}},\qquad
 \frac{d\tau}{d\chi}=\frac{\ell^{3/2}\sqrt{\ell-3-e^2}}{(1+e\cos\chi)^2\sqrt v}, \notag\\
 \frac{dt}{d\chi}&=\frac{\ell^2\sqrt{(\ell-2)^2-4e^2}}
 {(1+e\cos\chi)^2(\ell-2-2e\cos\chi)\sqrt v}. \label{eq:dar}
\end{align}
Integrating the first equation with the half-angle substitution gives
\[
 \nu^2=\frac{\ell}{\ell-6+2e}\,H(m),\qquad
 m=\frac{4e}{\ell-6+2e},\qquad
 H(m)=\left(\frac{2K(m)}{\pi}\right)^2 ,
\]
where $K(m)=\int_0^{\pi/2}(1-m\sin^2 u)^{-1/2}du$. We use the parameter $m$, the square of the modulus $\sqrt m$.

\begin{thm}\label{th:family}
For each $\nu>1$, let $m_1$ be the unique solution of $(1+m_1)H(m_1)=\nu^2$ in $(0,1)$. The entire family with this frequency ratio is given on $0\le m<m_1$ by
\[
 \boxed{\displaystyle
 \ell=\frac{12\nu^2}{2\nu^2-(2-m)H(m)},\qquad
 e=\frac{3mH(m)}{2\nu^2-(2-m)H(m)} .} \tag{2}
\]
The eccentricity ranges over $[0,1)$ and $\ell$ increases strictly. The energy also increases strictly.
\end{thm}
\begin{proof}
The function $H$ increases from one to infinity. Eliminating $\ell,e$ from the two preceding identities gives (2). The condition $e<1$ is equivalent to $(1+m)H(m)<\nu^2$ on the stated interval, where the denominator is positive. For $m>0$, we have $\ell-6-2e=4e(1-m)/m>0$. At zero we obtain $\ell=6\nu^2/(\nu^2-1)$.

To see monotonicity without differentiating $K$, let $\langle\cdot\rangle$ denote the average over $\chi$ and put $u=\sqrt{\ell/v}$. At fixed $\ell$,
\[
 \nu_e=\langle u\cos\chi/v\rangle>0\quad(e>0),\qquad
 \nu_\ell=\frac{\nu-\langle u^3\rangle}{2\ell}<0 .
\]
The first inequality follows by pairing opposite values of $\cos\chi$. The second uses $u>1$. Thus $\ell$ increases with $e$ at fixed $\nu$. The parameter $m$ traverses the family exactly once by uniqueness of $\ell$ for each $e$ and continuity of (2). Finally, putting $s=e^2$,
\[
 \partial_\ell E^2=\frac{(1-s)(\ell^2-8\ell+12+4s)}{\ell^2(\ell-3-s)^2},
 \qquad \partial_s E^2=\frac{(\ell-4)^2}{\ell(\ell-3-s)^2}.
\]
Both derivatives are positive in the stable domain. \end{proof}

\section{An orbital quantity that removes the ambiguity}
In Schwarzschild time the instantaneous angular velocity is $\dot\varphi=L(1-2/r)/(Er^2)$. Since $r>4$ and $(r-2)/r^3$ decreases for $r>3$, the extrema of $\dot\varphi$ occur at the apsides. Define
\[
 R=\frac{\dot\varphi_{\rm peri}}{\dot\varphi_{\rm apo}}
   =\left(\frac{1+e}{1-e}\right)^2\frac{\ell-2-2e}{\ell-2+2e},
 \qquad \eta=\frac{\sqrt R-1}{\sqrt R+1} .
\]
This is the orbital contrast used in \cite[Eq. (3)]{shaikh}. In particular, $\eta$ differs from the eccentricity defined via the instantaneous frequency of the $(2,2)$ mode of the wave. Relating the two definitions requires a radiation model.

\begin{thm}\label{th:inverse}
The map $(\ell,e)\mapsto(\nu,\eta)$ is a bijection from the stable domain onto $(1,\infty)\times[0,1)$. For any two points,
\[
 \boxed{\displaystyle
 |e_2-e_1|\le\frac43|\eta_2-\eta_1|
     +\frac{2}{9\sqrt3}\left|\log\frac{\nu_2}{\nu_1}\right| .} \tag{3}
\]
Neither constant can be reduced, even with the other held fixed.
\end{thm}
\begin{proof}
Put $F=\log R$, $d=\ell-2$, $B=d^2-4e^2$ and $w=\log\nu$. The partial derivatives are
\[
 F_e=\frac4{1-e^2}-\frac{4d}{B},\qquad F_\ell=\frac{4e}{B}.
\]
Since $d>4+2e$, we have $4d/B\le1$. On the curve of fixed $w$, we have $\ell_e\ge0$ by \S{}2. Hence
\[
 (\partial_e F)_w\ge \frac{3}{1-e^2},\qquad
 (\partial_e\eta)_w=\frac{1-\eta^2}{4}(\partial_e F)_w\ge\frac34 ,
\]
since $0\le\eta\le e$. As $e\to1$, we have $R\to\infty$, and at zero $\eta=0$. This establishes the bijection and the first inverse bound.

For the second bound we apply Jensen's inequality twice. By convexity of $u^3$ for $u>0$ and convexity of $v^{-1/2}$,
\[
 -2\ell\,\partial_\ell w
 =\frac{\langle u^3\rangle}{\nu}-1
 \ge\nu^2-1\ge\frac{6}{\ell-6}.
\]
At fixed $e$ it follows that $|(\partial_w F)_e|\le4e\ell(\ell-6)/(3B)$. Using $(\partial_e F)_w\ge F_e$ as a lower bound for the denominator in implicit differentiation gives
\[
 \left|\left(\frac{\partial e}{\partial w}\right)_\eta\right|
 \le\frac{e(1-e^2)}{3}\frac{\ell(\ell-6)}{B-d(1-e^2)}
 \le\frac{e(1-e^2)}{3}\le\frac{2}{9\sqrt3}.
\]
The second inequality follows from $B-d(1-e^2)-\ell(\ell-6)=\ell(1+e^2)+6(1-e^2)>0$. Integrating both bounds along two sides of a rectangle in $(w,\eta)$ gives (3).

The first constant is the limiting derivative of eccentricity with respect to contrast at $e=0$ as $\ell\downarrow6$, since there $(\partial_e\eta)_w=1-1/(\ell-2)$. For the second, fix $0<\eta<1$ and let $\ell\to\infty$. Then $w=3/\ell+O(\ell^{-2})$ and $\eta=e-e(1-e^2)/\ell+O(\ell^{-2})$. The expansions are analytic in $1/\ell$ near zero, so the derivative of eccentricity with respect to the logarithm of the frequency ratio at fixed contrast tends to $\eta(1-\eta^2)/3$. Choosing $\eta=1/\sqrt3$ proves optimality.
\end{proof}

\section{Computing with the third-order period}
Let $\theta=m\,d/dm$. The square $H=(2K/\pi)^2$ is the analytic solution with $H(0)=1$ of
\[
 \left[\theta^3-m(2\theta+1)(\theta^2+\theta+\tfrac12)
               +m^2(\theta+1)^3\right]H=0.
\]
This equation follows by taking the symmetric square of $\theta^2Y=m(\theta+1/2)^2Y$. For $H=\sum h_n m^n$ it gives
\[
 n^3 h_n=(2n-1)(n(n-1)+1/2)h_{n-1}-(n-1)^3 h_{n-2},\qquad
 h_0=1,\quad h_1=1/2 .
\]
Thus a single sequence of rational numbers parametrises the entire family in (2). The relation with the period $A(z)$ of \cite{PG09} is given explicitly by
\[
 S=1-6z-3z^2+(1-z)\sqrt{(1-z)(1-9z)},\quad
 m=64z^3/S^2,\quad H(m)=(S/2)A(z)^2 .
\]
Here $A(z)=\sum_{n\ge0}\sum_{j=0}^n\binom nj^2\binom{2j}j z^n$ for $0<z<1/9$. Indeed, if $\Delta=\sqrt{(1-z)(1-9z)}$, the roots of the cubic in \cite{PG09} are
\[
 y_0=\frac{z}{1-z},\qquad y_{1,2}=\frac{1-5z\mp\Delta}{8z}.
\]
The ratio $(y_1-y_0)/(y_2-y_0)$ equals $m$ and $4z(1-z)(y_2-y_0)=S/2$. On the cut $[y_0,y_1]$ the substitution $y=y_0+(y_1-y_0)\sin^2 u$ gives precisely the stated factor. Working in $m$ avoids algebraic inversion for each orbit.

\textbf{Error control.} Let $c_n=\binom{2n}n/4^n$. Integrating the binomial series term by term gives $2K/\pi=\sum c_n^2m^n$. Since $0<c_n\le1$,
\[
 0<h_n=\sum_{j=0}^n c_j^2c_{n-j}^2\le
 \sum_{j=0}^n c_j c_{n-j}=1 .
\]
With $s=\sqrt{1-m}$, the descending Landen transformation \cite[\S{}19.8(ii)]{dlmf} gives
\[
 H(m)=\frac4{(1+s)^2}\,H\left(\frac{m^2}{(1+s)^4}\right).
\]
We iterate this change of Legendre parameter, also studied in \cite{PG03,PG04}, until $m_*\le1/8$. The relative error of truncation at degree $N$ is then bounded by $m_*^{N+1}/(1-m_*)$, since $H(m_*)\ge1$. For $N=64$ the bound is less than $2.3\cdot10^{-59}$ in exact arithmetic. Rounding and error propagation in the recovery of $\ell,e$ are controlled separately.

\textbf{Inversion.} For a pair $(\nu,\eta)$ we apply bisection to (2) in $m$ to find the unique solution for the specified contrast. If $(1+m)H(m)\ge\nu^2$, the trial point lies at the upper endpoint or outside the admissible interval and we lower the right endpoint. In the program we use $y=-\log(1-m)$ to resolve orbits close to the separatrix more clearly. The guarantee in (3) concerns $e$. To convert errors into errors in the semilatus rectum one must also account for ill-conditioning in the limit $\nu\downarrow1$.

\textbf{The high-eccentricity endpoint.}
Theorem~\ref{th:family} allows us to control the endpoint opposite the circular orbit without assuming a particular number of minima.

\begin{thm}\label{th:edge}
Fix $\nu>1$, write $\epsilon=1-e^2$ and let $\ell_\infty$ denote the value of $\ell$ in (2) at $m=m_1$. Then $\ell_\infty>8$ and, as $\epsilon\downarrow0$,
\[
 \begin{aligned}
 T&=2\pi\ell_\infty^{3/2}\epsilon^{-3/2}(1+O(\epsilon)),\\
 Z&=1-\frac{3\epsilon}{2\ell_\infty}+O(\epsilon^{3/2}),\\
 \frac{dT}{de}&=6\pi\ell_\infty^{3/2}\epsilon^{-5/2}(1+O(\epsilon)).
 \end{aligned}
\]
At fixed $\nu$ there are only finitely many interior critical points of $T$. Every sufficiently high period level corresponds to exactly one orbit.
\end{thm}
\begin{proof}
As $e$ tends to one we obtain $\ell_\infty-8=4(1-m_1)/m_1>0$. Hence the average defining $\nu$ remains analytic and its derivative with respect to $\ell$ is negative. The implicit function theorem gives a function $\ell(\epsilon)$ analytic up to and including $\epsilon=0$.

Let $u=1+e\cos\chi$. In \eqref{eq:dar} we have
\[
 \frac{dt}{d\chi}=\frac{C(\epsilon,u)}{u^2},\qquad
 C(\epsilon,u)=
 \frac{\ell^2\sqrt{(\ell-2)^2-4e^2}}{(\ell-2u)\sqrt{\ell-4-2u}} .
\]
Since $\ell_\infty>8$, in a neighbourhood of $\{0\}\times[0,2]$ we have $C=C_0(\epsilon)+C_1(\epsilon)u+u^2 C_2(\epsilon,u)$ with analytic functions and $C_0(0)=\ell_\infty^{3/2}$. The integrals of $u^{-1}$ and $u^{-2}$ over one cycle are $2\pi/\sqrt\epsilon$ and $2\pi/\epsilon^{3/2}$, by the half-angle substitution and differentiation with respect to the constant term of $u$. Thus $T=2\pi(C_0+\epsilon C_1)\epsilon^{-3/2}+O(1)$ with a remainder analytic in $\epsilon$. This also proves the derivative formula. By the same decomposition, the coordinate-time average of $u$ is $\epsilon+O(\epsilon^{3/2})$. Now $d\tau/dt=(1-2u/\ell)/E$ and $E=1-\epsilon/(2\ell_\infty)+O(\epsilon^2)$, giving the formula for $Z$.

The derivative of $T$ is positive on a final interval and is analytic on every compact subinterval of $[0,1)$ in the variable $e$, including at zero. Analyticity and the divergence of $T$ rule out an accumulation of critical points. Outside the final interval $T$ is bounded. This proves the last assertion.
\end{proof}

\section{The proper-time clock and the area between two roots}
Another way to distinguish the branches is to use $Z=\mathcal T/T$. This is the coordinate-time average of $d\tau/dt$. It must be distinguished from the reciprocal ratio $T/\mathcal T$. In the conservative regime the relation between actions and redshift follows from the first law of binary mechanics \cite{letiec}. We give a direct proof for a test particle.

\begin{thm}\label{th:area}
Fix $\nu$ and suppose that two orbits with $e_-<e_+$ have the same radial period $T_*$. Along the corresponding curve of \S{}2 we have
\[
 \boxed{\displaystyle
 Z_+-Z_-=\int_{E_-}^{E_+}\left(1-\frac{T(E)}{T_*}\right)dE.} \tag{4}
\]
For consecutive roots the difference is nonzero, with sign determined by the integrand. In particular, if $T<T_*$ between the two roots, the more eccentric orbit has the larger value of $Z$.
\end{thm}
The period need not have a unique global minimum. The term ``consecutive'' excludes another root at the same level between the two selected roots.

\begin{proof}
Let $f(r)=1-2/r$ and consider the reduced radial action
\[
 {\mathcal J}_r(E,L)=\frac1\pi\int_{r_-}^{r_+}
       \frac{\sqrt{E^2-f(r)(1+L^2/r^2)}}{f(r)}\,dr .
\]
The integration limits are the turning radii of a single orbit. The roots are simple for $e>0$ in the stable domain. On differentiation the boundary terms vanish and the resulting inverse square-root singularities are integrable. We find
\[
 \partial_E{\mathcal J}_r=T/(2\pi),\qquad
 \partial_L{\mathcal J}_r=-\Phi/(2\pi)=-\nu .
\]
Integrating $p_\mu dx^\mu=-d\tau$ over one cycle also gives $-ET+L\Phi+2\pi{\mathcal J}_r=-\mathcal T$. Thus, for $J={\mathcal J}_r+\nu L$,
\[
 dJ=\frac{T}{2\pi}dE\quad(\nu\text{ fixed}),\qquad
 Z=E-\frac{2\pi J}{T}.
\]
Subtracting the two values at the same level $T_*$ and integrating the first equality proves (4). The sign follows because $E$ increases strictly by Theorem~\ref{th:family}. The formula extends by continuity to a circular endpoint.
\end{proof}

\begin{cor}\label{cor:fold}
Let $s=e^2$ and suppose that $T(s)$ at fixed $\nu$ has a nondegenerate interior minimum at $s_m$. Write $T_m=T(s_m)$ and $T''_m=d^2T/ds^2(s_m)>0$. For the two local roots at level $T_m+\epsilon$,
\[
 Z_+-Z_-=
 \frac{4\sqrt2\,(dE/ds)(s_m)}{3T_m\sqrt{T''_m}}\,
          \epsilon^{3/2}+O(\epsilon^{5/2})\qquad(\epsilon\downarrow0).
\]
\end{cor}
\begin{proof}
Take the analytic coordinate $y=(s-s_m)\sqrt{(T(s)-T_m)/(s-s_m)^2}$ with the positive square root. The quotient extends with value $T_m''/2$ and $T=T_m+y^2$. In (4) we integrate $(\epsilon-y^2)(dE/dy)/(T_m+\epsilon)$ between $-\sqrt\epsilon$ and $\sqrt\epsilon$. The initial value $dE/dy=(dE/ds)(s_m)\sqrt{2/T_m''}$ gives the leading term. The term linear in $y$ integrates to zero by parity and the remainder contributes $O(\epsilon^{5/2})$.
\end{proof}

The distance between the branches in $s$ is of order $\epsilon^{1/2}$. The difference in mean clock rates is smaller by a further factor of order $\epsilon$. In particular, a small absolute error in a comparison of times can hide a considerably larger difference in eccentricities.

\section{The circular threshold and the cubic law}
We represent $\nu$ by the reference radius $P=6\nu^2/(\nu^2-1)$ of the circular orbit. We use $T_0(P)=2\pi P^2/\sqrt{P-6}$. The threshold
\[
 P_c=\frac{39+\sqrt{145}}8=6.380199322349\ldots,\qquad
 \nu_c=\sqrt{P_c/(P_c-6)}=4.096485802989\ldots
\]
is the one obtained in \cite[Eq. (14)]{wbs} from the Jacobian of the two frequencies.

\textbf{Expansion at fixed frequency ratio.} The averages in \eqref{eq:dar} are analytic in $s=e^2$ near zero, since the change $\chi\mapsto\chi+\pi$ removes the odd terms and the denominators are uniformly bounded away from zero. The derivative $\nu_\ell$ is nonzero. With $k=\ell-6$ we obtain
\[
 \nu^2=\frac{\ell}{k}
 \left(1+\frac{3s}{2k^2}+\frac{123s^2}{32k^4}+O(s^3)\right),\qquad
 \ell=P+\frac{Ps}{4(P-6)}
       -\frac{P(4P-17)s^2}{64(P-6)^3}+O(s^3).
\]
Write $T/T_0(P)=1+A(P)s+B(P)s^2+O(s^3)$. To make the calculation of the coefficients reproducible, at fixed $\ell$ define
\[
 d_n(\ell)=\frac{\binom{2n}{n}}{4^n}[u^{2n}]
 \frac{1}{(1+u)^2(1-2u/(\ell-2))\sqrt{1-2u/(\ell-6)}} .
\]
The expression $T/T_0(\ell)$ equals $\sqrt{1-4s/(\ell-2)^2}\sum_{n\ge0}d_n(\ell)s^n$. Substituting the expansion of $\ell$ and multiplying by $T_0(\ell)/T_0(P)$ gives
\begin{align*}
 A(P)&=\frac{3(4P^2-39P+86)}{8(P-6)(P-2)},\\
 B(P)&=\frac{3}{128(P-6)^3(P-2)^3}\big(
 80P^6-2088P^5+21941P^4\\
 &\hspace{37mm}{}-118339P^3+345130P^2-519460P+321896\big).
\end{align*}
In particular, $A(P_c)=0$ and the following two coefficients are positive,
\[
 a=A'(P_c)=\frac{1015+31\sqrt{145}}{512},\qquad
 b=B(P_c)=\frac{23615+2855\sqrt{145}}{16384}.
\]
We also need the derivative of the energy at fixed frequency ratio. Substitution in \S{}2 gives
\[
 g=\partial_s E(P_c,0)=
 \frac{P_c-2}{\sqrt{P_c(P_c-3)}}
 \frac{4P_c^2-31P_c+62}{8(P_c-3)(P_c-2)^2}>0 .
\]
For every $\nu>\nu_c$ we have $6<P<P_c$ and $A(P)<0$. Thus $T$ initially decreases, and Theorem~\ref{th:edge} guarantees its divergence as $e\uparrow1$. There is an interior minimum. Every level strictly between the global minimum and the circular period gives at least two orbits with the same frequencies. This argument does not determine the number of additional roots.
\begin{thm}\label{th:cubic}
Let $\delta=P_c-P>0$ and put
\[
 k_0=\frac a{2b},\qquad D_0=\frac{a^2}{4b},\qquad
 C_0=\frac{ga^3}{6b^2}=0.01303689669925\ldots .
\]
For each fixed $0<\lambda<1$ and sufficiently small $\delta$, the level $T_*=T_0(P)(1-\lambda D_0\delta^2)$ has exactly two roots in a fixed neighbourhood of $s=0$ within the family. Let $s_\pm=e_\pm^2$ and $u=\sqrt{1-\lambda}$. Then
\begin{align*}
 s_\pm&=k_0(1\pm u)\delta+O(\delta^2),\notag\\
 \boxed{\displaystyle Z_+-Z_-=C_0(1-\lambda)^{3/2}\delta^3+O(\delta^4).}
 \tag{5}
\end{align*}
The difference $\eta_+-\eta_-$ is of order $\sqrt{\delta}$ and
\[
 \frac{\eta_+-\eta_-}{e_+-e_-}=1-\frac{1}{P_c-2}+O(\delta).
\]
\end{thm}
\begin{proof}
In a neighbourhood of $(P_c,0)$ the second derivative with respect to $s$ of $T/T_0$ is strictly positive since $b>0$. We substitute $s=\delta t$ and divide $(T-T_*)/T_0$ by $\delta^2$. This gives the analytic function
\[
 b(t-k_0)^2-D_0(1-\lambda)+O(\delta).
\]
The two zeros of the leading part are positive and simple. The implicit function theorem gives their continuations. Convexity excludes any further roots in this neighbourhood, and the level lies above the minimum. The local minimum occurs at $s=k_0\delta+O(\delta^2)$ and has relative value $1-D_0\delta^2+O(\delta^3)$.

In the area formula (4) we have $dE=(g+O(\delta))\delta\,dt$. Thus the coefficient of $\delta^3$ in the difference of the mean clock rates is
\[
 g\int_{k_0(1-u)}^{k_0(1+u)}
       [D_0u^2-b(t-k_0)^2]\,dt
 =\frac43 g D_0 k_0 u^3=C_0u^3 .
\]
Analyticity with varying endpoints gives the stated remainder. Finally $\eta=e(1-1/(P-2))+O(e^3)$, since $\ell=P+O(e^2)$. This proves the remaining assertions.
\end{proof}
The parameter $\lambda$ selects the height within the region of paired orbits near the threshold. The expansion is uniform when $\lambda$ stays in a compact subset of $(0,1)$. The result is local. Away from the threshold, the examples in \S{}9 are obtained by solving the exact equations numerically.

\textbf{Two scales of separation.} Let $c_\lambda=(1-1/(P_c-2))\sqrt{k_0}\,(\sqrt{1+u}-\sqrt{1-u})$. Eliminating $\delta$ at fixed $\lambda$ gives
\[
 \lim_{\delta\downarrow0}\frac{Z_+-Z_-}{(\eta_+-\eta_-)^6}
    =\frac{C_0u^3}{c_\lambda^6}.
\]
The sixth power describes this approach to the circular threshold. At a fixed interior minimum such as that of Corollary~\ref{cor:fold}, the separation in contrast is of order $\sqrt\epsilon$ by \S{}3 and that in mean clock rates is of order $\epsilon^{3/2}$. There the corresponding power is three.

\section{Computing both periods and the derivative of the radial period}
To evaluate $T$ and $\mathcal T$ we avoid differentiating integrals with moving endpoints. Let $m=4e/(\ell-6+2e)$, $\alpha=-2e/(1-e)$, $\beta=4e/(\ell-2+2e)$ and write
\[
 \Pi(n,m)=\int_0^{\pi/2}
 \frac{du}{(1-n\sin^2u)\sqrt{1-m\sin^2u}},\qquad
 {\bf E}(m)=\int_0^{\pi/2}\sqrt{1-m\sin^2u}\,du .
\]
For $e>0$, using the abbreviations $\Pi_n=\Pi(n,m)$,
\begin{align*}
 J_2&=\Pi_\alpha+\alpha\,\partial_\alpha\Pi_\alpha,\qquad
 J_3=\frac{\alpha J_2}{\alpha-\beta}
     +\frac{\beta^2\Pi_\beta-\alpha\beta\Pi_\alpha}{(\alpha-\beta)^2},\\
 Q&=\frac{4}{(1-e)^2\sqrt{\ell-6+2e}},\\
 \mathcal T&=Q\,\ell^{3/2}\sqrt{\ell-3-e^2}\,J_2,\qquad
 T=Q\,\frac{\ell^2\sqrt{(\ell-2)^2-4e^2}}{\ell-2+2e}\,J_3 .
\end{align*}
Indeed, on setting $\cos\chi=2\sin^2u-1$ in \eqref{eq:dar}, the additional factors are $(1-\alpha\sin^2 u)^{-2}$ and, for coordinate time, $(1-\beta\sin^2 u)^{-1}$. Partial fraction decomposition gives $J_3$. For the derivative we use
\[
 \partial_n\Pi_n=\frac{n{\bf E}(m)+(m-n)K(m)+(n^2-m)\Pi_n}
 {2(m-n)(n-1)n}.
\]
This follows by integration by parts. The boundary term comes from the function
\[
 u\longmapsto \frac{\sin u\cos u\sqrt{1-m\sin^2u}}{1-n\sin^2u},
\]
which vanishes at both endpoints. At the circular orbit we use the limit from \S{}6.

\textbf{Derivatives for the inversion.} In addition to the formula for $\nu_e,\nu_\ell$ in \S{}2, if $F_t=dt/d\chi$ and $c=\cos\chi$, we obtain
\begin{align*}
 \partial_\ell\log F_t
 &=\frac2\ell+\frac{\ell-2}{(\ell-2)^2-4e^2}
    -\frac1{\ell-2-2ec}-\frac1{2v},\\
 \partial_e\log F_t
 &=-\frac{4e}{(\ell-2)^2-4e^2}-\frac{2c}{1+ec}
    +\frac{2c}{\ell-2-2ec}+\frac c{v}.
\end{align*}
Thus $dT/de=T_e-T_\ell\nu_e/\nu_\ell$ at fixed $\nu$. The zeros of this expression detect the interior critical points of the frequency map. To check the area in (4) the code uses $dE/dy$, with $y=-\log(1-m)$ and $dH/dy=H({\bf E}/K-(1-m))/m$.

\section{\texorpdfstring{An example with two branches at $\nu=5$}{An example with two branches at ν=5}}
Two roots found numerically at the level of \S{}6 with $\lambda=1/2$ give the following data. The coordinate $m$ differs between the two orbits, and their radial periods coincide.
\begin{center}\small
\begin{tabular}{lrr}
\toprule
Variable & Lower-$e$ branch & Higher-$e$ branch\\\midrule
$\ell$ & 6.308062041224 & 6.653940758189\\
$e$ & 0.099940353798 & 0.316468161901\\
$m$ & 0.787020616243 & 0.983677979287\\
$E$ & 0.943486791632 & 0.948159976608\\
$Z$ & 0.720128340406 & 0.720148114244\\
$\eta$ & 0.076907811384 & 0.253634394881\\
\bottomrule
\end{tabular}
\end{center}
We have $T_*=488.713342519318$, $\Omega_r=0.0128565863882$ and $\Omega_\varphi=0.0642829319411$. In both cases the harmonic $n=-1,\ j=2$ has frequency $0.115709277494$. Its intensity cannot be inferred from this calculation.

The slopes of $T$ at fixed frequency ratio are $-35.51328$ and $73.15689$ per unit of $e$. The change of sign is visible in the figure because $E$ increases with $e$ along the curve.
\begin{center}
 \includegraphics[width=\linewidth]{pliegue.pdf}
\end{center}
{\small\textbf{Figure 1.} On the left, the shaded area is $T_*(Z_+-Z_-)$ by (4). On the right, the dotted line shows $\eta=e$, the weak-field limit. The red points represent the same two orbits in both panels.}

\textbf{Required precision.} If the orbital contrast were known with absolute error $10^{-3}$ and $\log\nu$ with error $10^{-4}$, then (3) would guarantee an error in eccentricity below $0.001347$. This calculation illustrates a deterministic property of the map. It does not incorporate waveform estimation errors or parameter covariances.

Applying the criterion to an observed signal would require a controlled relation between the extrema of the orbital angular velocity and those of the wave frequency. This distinction already appears in studies of eccentricity in binary signals \cite{shaikh,ramos}. Near the separatrix the evolution of the orbit between successive pericentres also matters.

\section{A range of frequency ratios and a test of cubic scaling}
We use the same level $T_*=T_0(1-D_0\delta^2/2)$ for all frequency ratios. We solved $T(y)=T_*$ on two branches with $\ell,e$ given by (2). The resulting pairs lie in the stable domain. The table gives differences taken in order of increasing eccentricity.
\begin{center}\small
\begin{tabular}{rrrrrr}
\toprule
$\nu$ & $T_*$ & $e_-$ & $e_+$ & $Z_+-Z_-$ & $\eta_+-\eta_-$\\\midrule
4.1&415.091951&0.008808&0.021288&$1.537\cdot10^{-12}$&0.009634\\
4.2&423.282685&0.045766&0.114304&$3.820\cdot10^{-8}$&0.053354\\
4.5&447.796928&0.079973&0.219448&$2.068\cdot10^{-6}$&0.110900\\
5&488.713343&0.099940&0.316468&$1.977\cdot10^{-5}$&0.176727\\
6&571.435228&0.107817&0.434199&$1.339\cdot10^{-4}$&0.275589\\
7.5&697.838104&0.102572&0.541738&$4.876\cdot10^{-4}$&0.382400\\
8&740.459938&0.099991&0.567986&$6.401\cdot10^{-4}$&0.410571\\
\bottomrule
\end{tabular}
\end{center}
The pair with $\nu=8$ includes $m=0.9999889003678\ldots$ on its upper branch. Three descending transformations sufficed before evaluating the recurrence in \S{}4. For $\nu=4.1$ the difference in mean clock rates is already of order $10^{-12}$. Comparing times rounded to a few digits would lose this difference.

For an independent numerical check of the local regime we fixed $\delta$ directly and computed $\nu=\sqrt{(P_c-\delta)/(P_c-\delta-6)}$ and the two proper times. With $\lambda=1/2$ let
\[
 Q_Z=\frac{Z_+-Z_-}{C_0\delta^3/2^{3/2}},\qquad
 Q_e=\frac{e_+-e_-}
 {\sqrt{k_0\delta}\big(\sqrt{1+1/\sqrt2}-\sqrt{1-1/\sqrt2}\big)} .
\]
\begin{center}\small
\begin{tabular}{rrrr}
\toprule
$\delta$&$Z_+-Z_-$&$Q_Z$&$Q_e$\\\midrule
$10^{-3}$&$4.63081\cdot10^{-12}$&1.004679463&1.001630957\\
$10^{-4}$&$4.61139\cdot10^{-15}$&1.000466754&1.000162870\\
$10^{-5}$&$4.60945\cdot10^{-18}$&1.000046664&1.000016285\\
$10^{-6}$&$4.60926\cdot10^{-21}$&1.000004666&1.000001628\\
$10^{-7}$&$4.60924\cdot10^{-24}$&1.000000467&1.000000163\\
$10^{-8}$&$4.60924\cdot10^{-27}$&1.000000047&1.000000016\\
\bottomrule
\end{tabular}
\end{center}
The first ratio tests the coefficient of the cubic law as well as its exponent. The second tests the separation in eccentricity without using the clocks. We solved the equations with a working precision of 68 decimal digits.

\section{Reproducibility, scope and open problems}
The command \texttt{python orbital.py} writes \texttt{resultados.json} with the pairs, the asymptotic tests and the checks on the fourteen orbits in the first scan.
\begin{center}\small
\begin{tabular}{lr}
\toprule
Comparison & Bound on largest observed difference\\\midrule
Direct integral of $d\varphi$ versus $2\pi\nu$ & $3\cdot10^{-64}$\\
$T$ from \S{}7 versus quadrature of \eqref{eq:dar} & $3\cdot10^{-63}$\\
$\mathcal T$ from \S{}7 versus quadrature of \eqref{eq:dar} & $2\cdot10^{-63}$\\
$H$ by recurrence versus $(2K/\pi)^2$, relative & $2\cdot10^{-67}$\\
$dT/de$ from \S{}7 versus numerical differentiation & $2\cdot10^{-62}$\\
Recovery of $\ell,e$ by 190 bisections & $9\cdot10^{-58}$\\
Rate difference versus normalised area in (4) & $2\cdot10^{-54}$\\
\bottomrule
\end{tabular}
\end{center}
We integrated the area by Gauss--Legendre quadrature with 48 nodes in $y$. The residuals in the table are numerical checks without interval certification. The truncation bound in \S{}4 and the stability estimate in (3) are analytic. The command \texttt{python simbolico.py} verifies the coefficients in \S{}6 by rational arithmetic and regenerates the plotted curves. The required packages are \texttt{mpmath}, \texttt{sympy} and \texttt{matplotlib}.

\textbf{Background.} The existence of paired orbits and the radius $P_c$ are given in \cite{wbs}. The relation with the actions is based on \cite{letiec}, and the orbital contrast follows \cite{shaikh}. Here we derive the inverse bound with its constants, the area between two roots and the joint local expansion at the threshold. The literature comparison is selective. We make no claim of priority.

\textbf{Further work.} It remains to determine whether each curve of fixed $\nu$ has at most one minimum of $T$ over the entire stable interval and to bound the effect of replacing the orbital contrast by a quantity computed from the radiation. Neither property is assumed here.

{\small
\section*{Code and reproducibility}
The manuscript, its LaTeX source and the accompanying computational material are archived together at Zenodo, DOI \href{https://doi.org/10.5281/zenodo.25935083}{10.5281/zenodo.25935083}. The archive README lists the scripts and gives the commands for reproducing the checks.

}
\end{document}